\documentclass[reqno,11pt]{amsart}

\usepackage{amsthm,amsmath,amssymb}

\usepackage{tikz}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\numberwithin{equation}{section}

\definecolor{greenedge}{RGB}{0,113,84}
\definecolor{blueedge}{RGB}{36,84,168}
\definecolor{rededge}{RGB}{168,51,40}
\hypersetup{bookmarksnumbered,
 pdftitle={Projected generically induced multijoints problem in R³},
 pdfauthor={Ting-Wei Chao},
 pdfsubject={A sharp entropy inequality for three-colored hypergraphs and a construction of real multijoints},
 pdfkeywords={multijoints, rainbow triangles, entropy, hypergraphs, incidence geometry}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}

\newcommand{\RR}{\mathbb R}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\quat}{\mathbf{H}}
\newcommand{\RP}{\mathbb{RP}^3}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\red}{\mathcal R}
\newcommand{\grn}{\mathcal G}
\newcommand{\blu}{\mathcal B}
\newcommand{\calQ}{\mathcal Q}
\newcommand{\calD}{\mathcal D}
\newcommand{\lgc}{\mathsf g}
\newcommand{\lbc}{\mathsf b}
\newcommand{\ii}{\mathbf i}
\newcommand{\jj}{\mathbf j}
\newcommand{\kk}{\mathbf k}
\newcommand{\pr}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\spn}{\operatorname{span}_{\RR}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\author[Ting-Wei Chao]{Ting-Wei Chao}
\title{Projected generically induced multijoints problem in \(\RR^3\)}

\begin{document}

\begin{abstract}
Let \(r\ge 2\) and color each edge of a finite simple \(r\)-uniform
hypergraph red, green or blue. Given \(R\) red, \(G\) green and \(B\)
blue edges, how many sets of \(r+1\) vertices contain an edge of each
color? Let \(T\) count these sets, each once. We prove by the entropy
method that \(T^2\le 2RGB\), with sharp constant \(2\) for every \(r\ge 2\).

This question arises from the multijoints problem in \(\RR^3\).
Given \(R\) red, \(G\) green and \(B\) blue lines, let \(J\) count the
points where three lines, one of each color, meet with linearly
independent directions. For projected generically induced configurations,
these points correspond exactly to the sets counted by \(T\).
For arbitrary lines, in contrast, we disprove Yu and Zhao's conjecture
\(J^2\le 2RGB\) by constructing configurations with \(J^2/(RGB)\)
tending to \(4\).
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A \emph{joint} of a finite set of lines in \(\RR^3\) is a point on three
lines with linearly independent directions. The pairwise intersections
of \(m\) planes in general position give \(\binom m2\) lines, with a
joint at each of the \(\binom m3\) triple intersections. Guth and Katz
\cite{GK} proved that \(L\) lines determine \(O(L^{3/2})\) joints.
Yu and Zhao \cite{YZ} found the sharp leading constant. Chao and Yu
\cite[Theorems 1.2 and 1.3]{CYj} proved that the plane construction is
optimal for \(L=\binom m2\) and characterized equality.

Now take \(R\) red, \(G\) green and \(B\) blue lines. A \emph{multijoint}
is a joint witnessed by one line of each color. Write \(J\) for the number
of distinct multijoints. Iliopoulou
\cite{Ili} proved \(J=O(\sqrt{RGB})\) in \(\RR^3\). Ruixiang Zhang
\cite{Zha} proved the multijoints conjecture in every dimension over
arbitrary fields, including Carbery's stronger version with multiplicities. In three dimensions, Yu and Zhao
\cite[Theorem 3.2 and Conjecture 3.3]{YZ} proved \(J^2\le 6RGB\)
and conjectured that
\begin{equation}\label{eq:conj}
                       J^2\le 2RGB.
\end{equation}

In Section~\ref{sec:remarks} we give a counterexample to \eqref{eq:conj}.
We view rotations of \(\RR^3\) as points in real projective three-space.
The rotations taking one prescribed unit vector to another form a line.
We choose three families of such lines so that every green--blue
intersection is a multijoint and \(J^2/(RGB)\) tends to \(4\).

\subsection{From joints to rainbow triangles}
Which configurations still satisfy \eqref{eq:conj}? Consider the
\emph{generically induced} configurations of Yu and Zhao
\cite[Section 3]{YZ}. Starting with the \(m\) planes above, retain
any subset of their intersection lines and give each retained line
one color. Form a graph with a vertex for each plane. For each retained
line, join the two planes defining it by an edge of the same color.
At the intersection of three planes the three possible lines correspond
to the edges of a triangle. Thus multijoints correspond exactly to
\emph{rainbow triangles}, those with one edge of each color.

Chao and Yu \cite[Theorem 1.1]{CYr} proved that the number \(T\) of
rainbow triangles satisfies \(T^2\le 2RGB\). See also
\cite{BBGL,CSY,CYp}. We show that the same sharp bound holds when
the lines come from hyperplanes in higher dimension and are then
projected to \(\RR^3\).

\newpage
\subsection{The projected problem}\label{sec:model}

Fix \(r\ge 2\) and a finite vertex set \(V\). Take affine hyperplanes
\(H_v\), \(v\in V\), in general position in \(\RR^{r+1}\). Thus any
\(k\le r+1\) of them meet in codimension \(k\), and no \(r+2\) meet.
For an \(r\)-set \(e\) and an \((r+1)\)-set \(s\), write
\[
       \ell_e=\bigcap_{v\in e} H_v,\qquad
       p_s=\bigcap_{v\in s} H_v .
\]
Choose some of the lines \(\ell_e\), give each a single color and
project them to \(\RR^3\) by a generic linear map \(\pi\).
We call the resulting configuration \emph{projected generically induced},
following Chao and Yu \cite[Definition 7.2]{CYj}.

The index sets alone determine the number of projected multijoints.
For each retained line \(\ell_e\), give \(e\) the color of the line.
Let \(T\) count the \((r+1)\)-sets \(s\) containing an \(r\)-set of
each color. We claim that \(s\mapsto\pi(p_s)\)
is a bijection from these sets to the projected multijoints.

Indeed, the defining equations of the hyperplanes indexed by \(s\)
give affine coordinates centered at \(p_s\). In these coordinates the
\(r+1\) lines \(\ell_{s\setminus\{v\}}\), \(v\in s\), are the coordinate
axes. A generic projection preserves the independence of every three
of these axes and separates the finitely many points \(p_s\). Hence
each \(s\) counted by \(T\) gives a distinct multijoint.

Conversely, take three lines witnessing a projected multijoint.
The affine span of any two source lines has dimension at most three.
There are only finitely many such spans, so a generic \(\pi\) is
injective on each of them. The first source line therefore meets
each of the other two. The two intersections project to the same point. Since \(\pi\) is
injective on the first line, the intersections coincide.

Let \(s\) be the union of the index sets of the first two lines.
These sets are distinct and no \(r+2\) hyperplanes meet. Thus
\(|s|=r+1\) and the common point is \(p_s\). Every hyperplane defining
the third line also passes through \(p_s\), so its index belongs to
\(s\). Hence \(s\) contains an \(r\)-set of each color, proving \(J=T\).

It therefore suffices to count such sets in an \(r\)-uniform hypergraph
on \(V\). Write \(\red,\grn,\blu\subseteq\binom Vr\) for the pairwise
disjoint families of red, green and blue edges. The \(r\)-subsets of an
\((r+1)\)-set are its \emph{faces}. We call an \((r+1)\)-set with a
face of each color a \emph{rainbow support}. Let \(\calQ\) be the
family of rainbow supports, so \(T=|\calQ|\).

\begin{theorem}\label{th:main}
Let \(r\ge2\). Suppose the edges of a finite simple \(r\)-uniform
hypergraph are partitioned into \(R\) red, \(G\) green and \(B\) blue
edges. If \(T\) denotes the number of sets of \(r+1\) vertices containing
at least one edge of each color, then
\[
                       T^2\le 2RGB.
\]
The constant \(2\) is sharp for every \(r\ge2\).
\end{theorem}

To see that the constant is sharp for every \(r\), we extend Yu and
Zhao's graph construction \cite[Section 3]{YZ}. Give the three perfect
matchings of \(K_4\) different colors. Replace each
vertex by a class of \(m\) vertices and each edge by all pairs between
the corresponding classes, keeping its color. Adjoin the same \(r-2\)
new vertices to every edge. A rainbow support consists of these new
vertices and one vertex from each of three distinct classes. Thus
\[
              R=G=B=2m^2,\qquad T=4m^3,
\]
which gives equality in Theorem~\ref{th:main}.

\newpage
\section{Entropy preliminaries}\label{sec:prelim}

All random variables are finite and logarithms are to base two. Write
\(p_x=\pr(X=x)\). The entropy of \(X\) and its conditional entropy
given \(Y\) are
\[
 \HH(X)=\sum_{x:p_x>0}p_x\log\frac1{p_x},\qquad
 \HH(X\mid Y)=\sum_y\pr(Y=y)\,\HH(X\mid Y=y),
\]
where the second sum is over the support of \(Y\). Factoring a joint
probability into a marginal and a conditional probability gives the
\emph{chain rule}
\[
                 \HH(X,Y)=\HH(Y)+\HH(X\mid Y).
\]
Concavity of the logarithm gives \(\HH(X)\le\log|\supp X|\), with equality
precisely for a uniform law on the support.

These two facts bound the entropy lost when we apply a map \(f\) to \(X\).
If \(Y=f(X)\), then \(\HH(X,Y)=\HH(X)\). If every fiber of \(f\) has
size at most \(m\), then given \(Y=y\) there are at most \(m\) possible
values of \(X\). Hence
\begin{equation}\label{eq:fiber}
           \HH(X)=\HH(Y)+\HH(X\mid Y)\le \HH(Y)+\log m .
\end{equation}

To prove Theorem~\ref{th:main}, we will sample two rainbow supports
that share a red face. A rainbow triangle has a unique red edge, but
a rainbow support may have several red faces. We therefore choose
one red face \(\rho(s)\) for each \(s\in\calQ\). For \(e\in\red\), write
\[
             \calQ_e=\{s\in\calQ:\rho(s)=e\}.
\]
Let \(S\) be a random rainbow support and put \(E=\rho(S)\). Given
\(E=e\), draw \(S'\) independently of \(S\) from the conditional law
of \(S\) on \(\calQ_e\). Thus \(S\) and \(S'\) have the same law
and \(\rho(S)=\rho(S')=E\).

The pair determines \(E\), and the two samples are independent given
\(E\). The chain rule therefore gives
\begin{equation}\label{eq:resample}
 \HH(S,S')=\HH(E)+2\HH(S\mid E)=2\HH(S)-\HH(E).
\end{equation}
The subtraction accounts for the red face shared by the two samples.

For instance, if \(S\) is uniform on \(\calQ\), then \(E=e\) with
probability \(|\calQ_e|/T\). Given this choice of \(e\), both samples
are uniform on \(\calQ_e\).

\section{The entropic inequality}\label{sec:proof}

We will encode the pair \((S,S')\) by a green face and a blue face
with a loss of at most one bit. By \eqref{eq:resample}, this is exactly the inequality below.

\begin{theorem}\label{th:entropy}
For each choice of red faces \(\rho\), there is a rule that takes
the pair \((S,S')\) of Section~\ref{sec:prelim} and two independent
fair bits and returns a green face \(G_*\) and a blue face \(B_*\)
from supports in \(\calQ_{\rho(S)}\). For every law of \(S\), if the
bits are independent of the pair, then
\begin{equation}\label{eq:entropy}
            2\HH(S)\le \HH(\rho(S))+\HH(G_*,B_*)+1 .
\end{equation}
\end{theorem}

The supports supplying \(G_*\) and \(B_*\) may differ from \(S\)
and \(S'\). All four supports have the same chosen red face.

\begin{proof}[Deduction of Theorem~\ref{th:main}]
For \(T>0\), let \(S\) be uniform on \(\calQ\). Then
\(\HH(S)=\log T\), \(\HH(\rho(S))\le\log R\) and \(\HH(G_*,B_*)\le\log(GB)\).
Substitution in \eqref{eq:entropy} gives \(2\log T\le\log(2RGB)\).
The case \(T=0\) is immediate.
\end{proof}

\subsection{Encoding two supports}\label{sec:encoding}

Let \(\calD=\{(s,t)\in\calQ^2:\rho(s)=\rho(t)\}\). Adding two fair bits
increases the entropy by two. We can therefore afford to lose three
bits when passing to the output. By \eqref{eq:fiber}, it suffices to
have at most eight inputs for each output.

\begin{lemma}\label{lem:eight}
There is a map
\[
 F:\calD\times\{-,+\}\times\{0,1\}\longrightarrow\grn\times\blu
\]
whose fibers have size at most eight. If \(s,t\in\calQ_e\), the output
faces come from supports in \(\calQ_e\).
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{th:entropy} assuming Lemma~\ref{lem:eight}]
Take \((S,S')\) as in \eqref{eq:resample}. Let
\(\tau\in\{-,+\}\) and \(\eta\in\{0,1\}\) be independent fair bits,
independent of \((S,S')\). Put \(X=(S,S',\tau,\eta)\) and
\((G_*,B_*)=F(X)\). By \eqref{eq:resample} and \eqref{eq:fiber},
\[
       2\HH(S)-\HH(\rho(S))+2=\HH(X)\le \HH(G_*,B_*)+3.
\]
Rearranging gives \eqref{eq:entropy}.
\end{proof}

To construct \(F\), we use the first bit \(\tau\) to choose which
vertex to omit from each support. Fix a total order on \(V\).
Among the vertices whose deletion from
\(s\) leaves a green face, let \(i_-(s)\) be the least and \(i_+(s)\)
the greatest. Define \(j_-(s),j_+(s)\) in the same way for blue. Use
the same order direction \(\tau\) for both colors and put
\[
       g_\tau(s)=s\setminus\{i_\tau(s)\},\qquad
       b_\tau(s)=s\setminus\{j_\tau(s)\}.
\]
The two omitted vertices are distinct. Both belong to \(\rho(s)\),
since deleting the only vertex outside \(\rho(s)\) leaves a red face.

For \(s,t\in\calQ_e\), the natural output is
\((g_\tau(s),b_\tau(t))\). If \(i_\tau(s)\ne j_\tau(t)\), the union
of these two faces contains all of \(e\). If the omissions agree,
the common vertex \(v\) disappears from both faces. We will use the
second bit \(\eta\) to replace \((s,t)\) by a pair whose output retains
\(v\).

To make this replacement reversible, consider all pairs that lose
the same vertex. For fixed \(e,\tau,v\), they form \(A\times B\), where
\[
 A=\{z\in\calQ_e:i_\tau(z)=v\},\qquad
 B=\{z\in\calQ_e:j_\tau(z)=v\}.
\]
The lists are disjoint since \(i_\tau(z)\ne j_\tau(z)\). For a pair
in \(A^2\), the first support omits \(v\) for green and the second
retains it for blue. For a pair in \(B^2\), the first retains \(v\) for green and the
second omits it for blue. Since
\(2|A||B|\le |A|^2+|B|^2\), we can fix an injection
\begin{equation}\label{eq:injection}
       A\times B\times\{0,1\}\ \hookrightarrow\ A^2\sqcup B^2 .
\end{equation}
When \(i_\tau(s)=j_\tau(t)=v\), apply this injection to
\((s,t,\eta)\) and call the resulting pair
\((P,Q)\). Give it the label \(\lgc\) if it lies in \(A^2\) and
\(\lbc\) if it lies in \(B^2\). If the original omissions were distinct,
keep \((P,Q)=(s,t)\) and use \(\eta\) as the label.

In either case \(P,Q\in\calQ_e\) and \(i_\tau(P)\ne j_\tau(Q)\).
We define the output by
\[
            F(s,t,\tau,\eta)=(g_\tau(P),b_\tau(Q)).
\]
To bound the number of inputs giving this output, we keep track of
\((\tau,P,Q)\) and the label \(\lambda\) assigned above. We call
\((\tau,P,Q,\lambda)\) a \emph{certificate}. By construction,
\begin{equation}\label{eq:labels}
\begin{array}{c@{\qquad}l}
 \lambda=0\text{ or }1 & i_\tau(P)\ne j_\tau(Q),\\
 \lambda=\lgc & i_\tau(P)=i_\tau(Q),\\
 \lambda=\lbc & j_\tau(P)=j_\tau(Q).
\end{array}
\end{equation}
A certificate determines the input. For labels \(0,1\) we read it off
directly. For \(\lgc,\lbc\) we recover \(e=\rho(P)\) and the common
omission \(v\) in the indicated color. We can then invert the fixed
injection \eqref{eq:injection} for \(e,\tau,v\). Thus it suffices to
bound the number of certificates for a fixed output.

\subsection{At most eight certificates per output}\label{sec:fibers}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:eight}]
Fix an output \((g,b)\) and put \(U=g\cup b\).
For \(P=Q\), the two distinct omissions give \(U=P=Q\), leaving at most
four labels for each of two directions. For \(P\ne Q\), the supports
share \(e=\rho(P)=\rho(Q)\) and have different vertices outside \(e\).
The omissions are distinct elements of \(e\), so \(U=P\cup Q\) has
size \(r+2\). Thus the output distinguishes the two cases.

Suppose \(|U|=r+2\). Color each pair \(uv\) in \(U\) by the color of
\(U\setminus\{u,v\}\), leaving it uncolored if this edge is absent.
Write \(S_u=U\setminus\{u\}\). Whenever \(S_u\in\calQ\), let \(u\)
choose the unique \(v\) with \(\rho(S_u)=U\setminus\{u,v\}\).
Mutual choices form a matching \(M\) independent of \(\tau\).

If \((P,Q)=(S_u,S_v)\), then \(u\in U\setminus g\) and
\(v\in U\setminus b\). The equality \(\rho(P)=\rho(Q)\) forces
\(uv\in M\). Since \(U\setminus g\) and \(U\setminus b\) are disjoint
pairs, at most two edges of \(M\) join them. One candidate allows at most eight
certificates. If there are two, they are the horizontal edges below.
\begin{center}
\begin{tikzpicture}[
  vertex/.style={circle,draw=black!78,line width=.65pt,fill=white,
    minimum size=18pt,inner sep=0pt,text height=5.4pt,text depth=1.4pt},
  match/.style={line width=1.25pt,rededge},
  diagonal/.style={draw=black!54,line width=.82pt,
    dash pattern=on 3pt off 2.4pt,line cap=round},
  side/.style={line width=1.5pt},
  label text/.style={font=\normalsize,inner sep=2.5pt}]
  \def\sideLength{3.2cm}
  \node[vertex] (u) at (0,\sideLength) {\(u\)};
  \node[vertex] (v) at (\sideLength,\sideLength) {\(v\)};
  \node[vertex] (x) at (0,0) {\(x\)};
  \node[vertex] (y) at (\sideLength,0) {\(y\)};
  \draw[diagonal] (u) -- (y);
  \draw[diagonal,preaction={draw=white,line width=4pt,solid}] (x) -- (v);
  \draw[match] (u) -- node[label text,above=3pt] {\((S_u,S_v)\)} (v);
  \draw[match] (x) -- node[label text,below=3pt] {\((S_x,S_y)\)} (y);
  \draw[side,greenedge] (u) -- node[label text,left=7pt]
       {\(U\setminus g=\{u,x\}\)} (x);
  \draw[side,blueedge] (v) -- node[label text,right=7pt]
       {\(U\setminus b=\{v,y\}\)} (y);
\end{tikzpicture}
\end{center}
Each diagonal that permits an extra label for one candidate rules out
a choice of \(\tau\) for the other. For example, a green \(vx\) may allow
the top candidate's label \(\lgc\). The bottom candidate must then
choose \(u\) over \(v\) for green in \(S_x\), eliminating one direction.

To account for both diagonals, put
\[
 p=\ind_{\{vx\ {\rm green}\}}+\ind_{\{uy\ {\rm blue}\}},\qquad
 q=\ind_{\{uy\ {\rm green}\}}+\ind_{\{vx\ {\rm blue}\}} .
\]
The top candidate must omit \(x\) from \(S_u\) for green and \(y\)
from \(S_v\) for blue. By \eqref{eq:labels}, label \(\lgc\) also requires
\(S_v\) to omit \(x\) for green, so \(vx\) must be green. Likewise
\(\lbc\) requires \(uy\) blue. This gives at most \(2+p\) labels.
If \(uy\) is green, \(x\) must be preferred to \(y\). If \(vx\) is
blue, \(y\) must be preferred to \(x\). Since both choices use
the same \(\tau\), these conditions leave at most \(2-q\) directions.
Exchanging rows swaps \(p\) and \(q\), so we obtain at most
\[
             (2+p)(2-q)+(2+q)(2-p)=8-2pq\le8
\]
certificates. Each determines at most one input, as required.
\end{proof}

\section{A remark on unrestricted multijoints}\label{sec:remarks}

For unrestricted lines the following construction disproves \eqref{eq:conj}.

\begin{proposition}\label{prop:phase}
For integers \(n\ge3\) and \(N\ge2\), put \(d=\binom n2\). There are
three disjoint families of lines in \(\RR^3\) with
\begin{equation}\label{eq:counts}
 R=n(n-1),\qquad G=B=2nN^d,\qquad
 J=4n(n-1)(N-1)N^{d-1}.
\end{equation}
Every multijoint lies on exactly one line of each color. In particular,
\[
          \frac{J^2}{RGB}=4\left(1-\frac1n\right)
                            \left(1-\frac1N\right)^2 .
\]
\end{proposition}

\begin{proof}
We view rotations as points of \(\RP\). The rotations sending a fixed
unit vector to a prescribed target form a line. We take the green and
blue reference vectors in a common plane. A rotation sending two
independent vectors in this plane to their targets must send the normal
to a normal of the target plane. This gives the red line. We choose the
angles so that each green--blue intersection corresponds to a grid step.

To describe these lines explicitly, identify \(\RR^4\) with the quaternions
\(\quat\) with basis
\(1,\ii,\jj,\kk\) and \(\ii^2=\jj^2=\kk^2=\ii\jj\kk=-1\).
The unit imaginary quaternions form \(S^2\). Each \([q]\in\RP\)
acts on the imaginary space by the rotation \(D_q:x\mapsto qxq^{-1}\).
Indeed \(\cos(t/2)+v\sin(t/2)\) gives rotation through \(t\) about
\(v\in S^2\), and only real scalars commute with all imaginary quaternions.

For \(u,b\in S^2\) the rotations taking \(u\) to \(b\) form the line
\[
                 L(u,b)=\{[q]:qu=bq\}.
\]
Choose \(q_0\) with \(D_{q_0}u=b\). Then \(qu=bq\) precisely when
\(q_0^{-1}q\) commutes with \(u\), so the solution plane is
\(q_0\spn\{1,u\}\). At any \([q]\) on this line its direction is
represented by \(qu\) modulo \(\RR q\).

For the green and blue targets choose \(b_1,\ldots,b_n\in S^2\)
with every three independent. Put
\[
 \alpha_{ij}=\arcsin(b_i\cdot b_j),\qquad
 a_{ij}=\frac{b_i\times b_j}{\|b_i\times b_j\|}\quad (i\ne j).
\]
To distinguish the \(d\) grid steps, we require \(\pi\) and the angles
\(\alpha_{ij}\), \(i<j\), to be linearly independent over \(\QQ\).
Suppose an integer relation
\(c_0\pi+\sum_{i<j}c_{ij}\alpha_{ij}=0\) holds on an open set, with
\(c_{ij}\ne0\) for some pair. At a configuration in this set vary \(b_i\)
and \(b_j\) along great circles, both with initial unit tangent \(a_{ij}\).
With parameters \(s,t\) their inner product becomes
\[
                (b_i\cdot b_j)\cos s\cos t+\sin s\sin t .
\]
At the origin its two first derivatives vanish and its mixed derivative
is one. The mixed derivative of the relation is therefore
\(c_{ij}/\sqrt{1-(b_i\cdot b_j)^2}\ne0\), since every other term depends
on at most one parameter. This contradicts the assumed relation.

The configurations with every three vectors independent form a nonempty
open set, as we can choose each vector off finitely many great circles.
Each nontrivial relation defines a relatively closed set with empty
interior, so Baire's theorem lets us avoid all countably many relations.

We assign an angle to each grid point. Index the coordinates of
\(m\in I=\{0,\ldots,N-1\}^d\) by pairs \(i<j\) and set
\[
       x_m=\sum_{i<j}m_{ij}\alpha_{ij},\qquad
       u(x)=\cos x\,\jj+\sin x\,\kk.
\]
The blue reference vectors are a quarter-turn from the green ones.
Take both signs in each family.
\begin{align*}
 \red&=\{L(\ii,\pm a_{ij}):1\le i<j\le n\},\\
 \grn&=\{L(u(x_m),\pm b_i):1\le i\le n,\ m\in I\},\\
 \blu&=\{L(u(\tfrac{\pi}{2}+x_m),\pm b_i):1\le i\le n,\ m\in I\}.
\end{align*}
The \(2d\) red targets are distinct since a repeated normal axis would
put three of the \(b_i\) in a plane through the origin. The red lines
are disjoint fibers of \([q]\mapsto D_q\ii\).

For a green line \(L(u(x_m),\sigma b_i)\) and a blue line
\(L(u(\pi/2+x_{m'}),\tau b_j)\), with \(\sigma,\tau\in\{-1,1\}\),
the reference vectors have inner product
\[
 u(x_m)\cdot u(\tfrac{\pi}{2}+x_{m'})
       =\cos(x_m-x_{m'}-\tfrac{\pi}{2})=\sin(x_m-x_{m'}).
\]
Rational independence excludes \(x_m-x_{m'}\equiv\pi/2\pmod\pi\).
Thus the reference vectors are nonparallel, ruling out \(i=j\).
For \(i\ne j\), the lines meet precisely when the targets have the same
inner product. The rotation is then unique since the two images also
determine the image of the cross product.

The target inner product is \(\sin z\) for \(z=\sigma\tau\alpha_{ij}\).
Thus \(x_m-x_{m'}\) must equal \(z+2k\pi\) or \(-z+(2k+1)\pi\).
Rational independence leaves only \(z\), so the lines meet precisely when
\[
                   m-m'=\sigma\tau e_{ij},
\]
where \(e_{ij}\) is the unit vector in coordinate \(\{i,j\}\).

At the intersection \([q]\), we have \(D_q\ii=\pm a_{ij}\) because
the two reference vectors span \(\ii^\perp\). This gives a red line
through \([q]\). The three directions are represented modulo \(\RR q\)
by \(q\ii,qu(x_m),qu(\pi/2+x_{m'})\). They are independent since left
multiplication by \(q\) is invertible, so \([q]\) is a multijoint.

To count each point once, we check that lines of each color are pairwise
skew. Within green or blue, an intersection for \(i\ne j\) would require
\(\cos(x_m-x_{m'})=\pm\sin\alpha_{ij}\), contrary to rational independence.
For \(i=j\) it forces \(m=m'\) and equal signs. Lines of different
colors cannot coincide since their reference vectors are nonparallel.

For each ordered pair \(i\ne j\) and each of four sign choices, the
unit step loses one boundary layer of the grid. There are \(N-1\)
choices in coordinate \(\{i,j\}\) and \(N\) in every other coordinate.
Skewness prevents repetitions, giving \eqref{eq:counts}.

Choose a linear form \(h\) nonzero at all joints and at one point of
each line, avoiding finitely many hyperplanes in the dual space.
The slice \(h=1\) gives affine lines in \(\RR^3\). At each joint
\([q]\) the isomorphism \(\ker h\to\quat/\RR q\) preserves independence
of the three directions.
\end{proof}

Taking \(n=3\) and \(N=8\) gives \(J^2/(RGB)=49/24>2\).
As \(n,N\to\infty\) the ratio tends to \(4\). Together with the upper
bound \cite[Theorem 3.2]{YZ} (see also \cite[Theorem 1.10(a)]{TYZ}),
this puts the optimal constant between \(4\) and \(6\).

\begin{question}
Is \(4\) the best constant in \(J^2\le C RGB\) for arbitrary
line families in \(\RR^3\)?
\end{question}

\section*{Statement on the use of AI}
We used ChatGPT to generate the proofs and to write this paper.
The author fully understands the proof in Section~\ref{sec:proof}
and takes full responsibility for the entire paper.
We do not like the proof in Section~\ref{sec:proof}. We believe that
the mixture bound \cite[Lemma 3.9]{CYt} should yield a stronger entropy
inequality, analogous to the one for rainbow triangles in our joint work
with Maya Sankar and Hung-Hsun Hans Yu \cite[Theorem 1.3]{CSY}.

\end{document}